\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\usepackage{tikz}
\definecolor{highlight}{RGB}{10,85,97}
\newcommand{\runningtitle}{Local consistency and coset refutations}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Local Consistency and Proof Complexity for Finite Group Coset Constraints},
  pdfkeywords={proof complexity, local consistency, group cosets, polynomial calculus, sums of squares}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem*{remark*}{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\F}{\mathbb F}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\setlist{itemsep=2pt,topsep=4pt}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.1em}
\allowdisplaybreaks[2]
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathcal C}
\newcommand{\Sset}{\mathcal S}
\newcommand{\I}{\mathcal I}
\newcommand{\N}{\mathcal N}
\newcommand{\im}{\operatorname{im}}

\newcommand{\SOS}{\mathrm{SOS}}
\newcommand{\Res}{\mathrm{Res}}
\newcommand{\av}{\mathsf{E}}
\begin{document}
\title{Local Consistency and Proof Complexity\\[2pt]for Finite Group Coset Constraints}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\vspace{-2em}
\begin{abstract}
How far can algebraic proofs improve on ordinary local consistency
for an individual system of finite group coset constraints?
For an inconsistent instance let $w$ be the first radius at which
a local table empties. If the field characteristics avoid the group
orders, the synchronized algebraic width $\lambda$ satisfies
$\lambda\le w\le3\lambda-1$. The upper bound is attained at
$\lambda=3$. Its leading coefficient is optimal even for parity
constraints of arity at most three. It is also optimal for
the minimum formal degree in polynomial calculus with resolution
(PCR).
The proof uses commuting averages over normal projection kernels
and works for nonabelian groups. These averages also give a positive
semidefinite real moment form. With bounded group orders and arity,
the minimum size $s$ of a refutation of the direct encoding satisfies
$cw^2/n\le\log(2+s)\le Cw\log(en/w)$ on $n$ coordinates, even for
proofs combining several fields, resolution, real sums of squares,
clause exchange and branching.
\end{abstract}


\section{Local consistency and refutation}\label{sec:intro}

Consider a graph in which each vertex prescribes the parity of
its incident edge bits. If the prescribed parities sum to one
modulo two, adding the equations immediately gives a contradiction.
A local table procedure can take much longer to see it. Over a
field of odd characteristic, can low-degree algebra recover the
shortcut? What if several such fields cooperate?
We show that, up to a factor of three in width, local tables
already capture their power. The same comparison applies to
cosets in products of arbitrary finite groups away from the
relevant primes.

\subsection{Results}

There are $n\ge1$ coordinates, each taking values in a finite
group $G_i$ of order at most $B$. A constraint on $U$ allows a
left coset of a subgroup of $\prod_{i\in U}G_i$, or the empty set.
Write $r$ for the maximum of one and the input arities.
We consider inconsistent instances $F$. At a level $v\ge r$ keep
a table on every set of at most $v$ coordinates. Start with the
locally legal tuples, and remove tuples whose restrictions or
required extensions are missing. Let $w=w(F)$ be the least $v$
at which a table empties. Section~\ref{sec:model} specifies the
two deletion rules and the encoding.

One bit expresses each possible value of a coordinate.
The clauses enforce exactly one value and forbid individual
disallowed tuples. Write $D_K$ for minimum formal refutation
degree in polynomial calculus with resolution (PCR) over $K$,
$D_{\SOS}$ for minimum real sum-of-squares (SOS) degree, and $W_{\Res}$
for minimum resolution width. The synchronized width
$\lambda_{\Sset}$ of~\cite{LiW} measures the support needed when
fields close their spaces of equations and exchange excluded tuples. Definitions and cost conventions are given below.

\begin{theorem}[Instance-wise comparison]\label{thm:width}
Let $\Sset$ be a finite nonempty set of fields, each of
characteristic zero or of characteristic dividing none of the
orders $|G_i|$. Then
\begin{align}
 \lambda_{\Sset}&\le w\le 3\lambda_{\Sset}-1,\label{eq:sync}\\
 D_K&\le\max\{B,w\},\qquad
 w\le\max\{r,3D_K-2\} \quad(K\in\Sset).\label{eq:pc}
\end{align}
Without any characteristic hypothesis we have
\begin{align}
 D_{\SOS}&\le\max\{2w,w+B-1\},\qquad
 w\le r+3\lfloor D_{\SOS}/2\rfloor,\label{eq:sos}\\
 W_{\Res}&\le\max\{B,w,w+B-2\},\qquad w\le\max\{r,W_{\Res}+1\}.\label{eq:res}
\end{align}
The upper bounds on $D_K$ and $\lambda_{\Sset}$ hold over arbitrary fields.
\end{theorem}

\begin{theorem}[Sharpness]\label{thm:sharp}
Take a nonempty finite set $\Sset$ of fields of characteristic
different from two. Among systems of parity constraints on at most three bits per
equation there is an instance with $(w,\lambda_{\Sset},D_K)=(8,3,4)$.
For each $m\ge2$ there is also an instance with
\[
    w=3m,\qquad \lambda_{\Sset}=m+1,\qquad m+1\le D_K\le m+2 .
\]
Both degree claims hold for every $K\in\Sset$.
\end{theorem}

Thus one cannot replace $3\lambda_{\Sset}-1$ by
$3\lambda_{\Sset}-2$. Neither comparison admits a leading
coefficient smaller than three, even with an additive constant.

We count written proofs, charging used premises, expanded
polynomials and every certificate for a transmitted clause.
A proof may branch on input bits. A clause certified in one field
can be used in another, but internal polynomial lines remain private.
The strongest model also admits resolution and real sums of squares
as certifying methods.

\begin{theorem}[Proof size]\label{thm:size}
Fix bounds on $B$ and $r$. With the fields of
Theorem~\ref{thm:width}, let $s$ be minimum size in any of the
following models.
\begin{enumerate}
\item PCR over any one specified field of $\Sset$, resolution
alone, or real sums of squares alone.
\item PCR with a field chosen separately at each leaf of a decision tree,
sequential PCR clause exchange, or PCR exchange at tree nodes.
\item Clause exchange with all three kinds of certificates, with
or without branching.
\end{enumerate}
For constants $c,C>0$ depending only on the two bounds,
\begin{equation}\label{eq:size}
      c\,\frac{w^2}{n}\ \le\ \log(2+s)\
           \le\ C w\log(en/w).
\end{equation}
The lower bound allows arbitrarily wide messages, any number of
exchanges and unrestricted formal degrees. The resolution and real
bounds do not need any field to be available.
\end{theorem}

\begin{corollary}[Two scales]\label{cor:scales}
Under the hypotheses of Theorem~\ref{thm:size}, on any sequence with $n\to\infty$, for each cost above,
\[
 \begin{aligned}
 s=\exp(\Theta(n))&\quad\Longleftrightarrow\quad w=\Omega(n),\\
 \log(2+s)=o(n)&\quad\Longleftrightarrow\quad w=o(n).
 \end{aligned}
\]
If a mixed proof costs $s$, then in any one of the fields there
exists a PCR refutation of size at most
$\exp(Cu\log(en/u))$, where
$u=\min\{n,C_0\sqrt{n\log(2+s)}\}$ for a suitable constant $C_0$.
\end{corollary}
\begin{proof}
Put $x=w/n$. The upper bound divided by $n$ tends to zero as
$x\to0$, and the lower bound divided by $n$ is bounded away from
zero whenever $x$ is. Apply these observations also on subsequences.
The simulation follows since $w\le u$ and $y\log(en/y)$ is
nondecreasing for $0<y\le n$.
\end{proof}

For example, polynomial mixed size implies single-field size
$\exp(O(\sqrt n\,\log^{3/2}(2+n)))$. The estimates leave a gap
at intermediate widths. They give neither a polynomial simulation
nor a running-time bound for translating a supplied proof.

\paragraph{Which primes matter.}
When $w>r$, it suffices throughout to exclude the prime divisors
of the \emph{surviving singleton table sizes} at level $w-1$.
These sizes can be smaller than the ambient orders.
For $w=r$ no exclusion is needed. The last example in
Section~\ref{sec:example} illustrates the difference and the
failure of the degree lower bound in a matching characteristic.

\subsection{What is known and what is compared here}

\paragraph{Decision and width.}
Cosets are preserved by the coordinatewise operation
$(x,y,z)\mapsto xy^{-1}z$. For fixed finite data, polynomial-time
decision follows from the Mal'tsev algorithm of Bulatov and
Dalmau~\cite{BD}. Lasota~\cite{Lasota} characterizes bounded
width for coset templates. Our parameter $w$ is measured on
one inconsistent instance and can vary within a fixed language.

The relation between local extension and resolution has substantial
precedent. Atserias and Dalmau~\cite{AD} characterize resolution
width by pebble games. Jeavons and Petke~\cite[Theorem~1]{JP}
give an exact correspondence for negative hyper-resolution on
the direct encoding. Atserias and Ochremiak~\cite[Lemma~22 in
the full version]{AO} compare pebble games with ordinary resolution
on individual CSP encodings. We include the comparison for our
many-sorted encoding to fix the constants and the cost of the
upper bound.

The tables here require only individual tuple extensions.
Cohomological consistency has additional tests. Conneryd,
Ghannane and Pang~\cite{CGP} study the latter and other hierarchies
via ideal reductions. Goel~\cite[Theorem~2.4]{Goel} proves a
bounded-scope ideal-membership result for satisfiable $p$-group
instances in characteristic $p$. Wu and Peng~\cite[Theorem~1.1]{WP}
prove bounded cohomological consistency for cosets of finite groups
of bounded order and arity.

\paragraph{Algebraic lower bounds and real moments.}
We use polynomial calculus~\cite{CEI} with twin
variables~\cite{ABRW}. Buss et al.~\cite{BGIP} developed
characteristic-dependent lower bounds using binomial relations.
Berkholz and Grohe~\cite{BG} use group constraints for lower bounds
on graph isomorphism. For parity and real certificates see
Grigoriev~\cite{Grig}. Size--width and size--degree bounds with a quadratic
exponent are classical~\cite{BW,IPS,MN,AH}.

There are also direct precedents for passing from restricted
algebraic deductions to feasible moment matrices.
Schoenebeck~\cite[Lemma~13 in the full version]{Schoenebeck}
treats XOR, Tulsiani~\cite[Theorem~4.2 in the full version]{Tul}
treats linear systems over prime fields, and
Chan~\cite[Appendix~G of the report]{Chan} treats translates of a
fixed subgroup of a power of a finite abelian group.
Atserias and Ochremiak~\cite[Theorems~15 and~17 in the full
version]{AO} give hard families of linear systems over finite
abelian groups.

To see the overlap precisely, suppose the arity is at most $2t$
in Chan's setting and the tables survive through $3t$.
In a step of his character calculus the two characters and their
quotient each have support at most $2t$. Every involved coordinate
occurs in at least two of the three supports, so their union has
size at most $3t$. On that table the two equations imply the third.
Projectivity makes the new equation valid on its own support.
Thus no contradiction is derivable at character width $2t$,
and Chan's Theorem~G.4 yields a value-one $t$-round Lasserre
solution. Our proof constructs the moment form directly from the
given tables. The groups may differ across coordinates, the
subgroups may vary, and no commutativity is needed.

\paragraph{Exchange.}
The synchronized closure and PCR exchange models are
from~\cite{LiW}. For finite fields, \eqref{eq:sync} together
with~\cite[Corollary~5.3]{LiW} already gives the sequential and
branching PCR exchange bounds. The new comparison starts with
ordinary consistent tables and produces a common zero test
preserved even by multiplication after cancellation.
Section~\ref{sec:maps} proves this using conditional averages.
Sections~\ref{sec:degree} and~\ref{sec:lower} apply the same
tables to formal degree, real inequalities and mixed certificates.
Section~\ref{sec:example} proves sharpness.

\section{Local consistency and proof rules}\label{sec:model}

\subsection{The surviving tables}

Let $E$ be the coordinate set and $X_U=\prod_{i\in U}G_i$.
The empty product has one element. For $r\le v\le n$ initialize
$C(U)$ for $|U|\le v$ with the tuples satisfying every constraint
whose scope is contained in $U$. For each $U\subseteq V$ within
the radius, apply both updates to a fixed point:
\begin{equation}\label{eq:tables}
 C(U)\gets C(U)\cap\pi_U C(V),\qquad
 C(V)\gets C(V)\cap\pi_U^{-1} C(U).
\end{equation}
Here $\pi_U$ is projection from $X_V$. Detection means that some
table is empty. Detection at $n$ follows from inconsistency.

A \emph{projective family} through radius $v$ consists of nonempty
tables $\C(U)$ with $\pi_U\C(V)=\C(U)$ for all the inclusions above.
It respects the instance if each tuple satisfies every constraint
whose scope is contained in the domain of that tuple. We use the same terminology on other finite coordinate
sets, with all scopes understood to lie in the coordinate set even
when a radius exceeds its size.

\begin{lemma}\label{lem:tables}
At a nondetecting level, the terminal tables form the greatest
projective family respecting $F$. Each is a coset. At a detecting
level no respecting projective family exists, even with arbitrary
sets as tables.
\end{lemma}
\begin{proof}
Every respecting family survives initialization and each update.
At termination the two inclusions give exact projection.
If one table empties, the empty-scope table empties and so do
all the others. This proves independence of the update order. Projections and inverse
images under coordinate projections preserve cosets. A nonempty
intersection of cosets is the translate of the intersection of
their subgroups by any common point. This proves the last structural
assertion throughout the computation.
\end{proof}

For a projective family of cosets and $a\in\C(J)$, write
\begin{equation}\label{eq:cond}
 \C^a(U)=\{x:(a,x)\in\C(J\cup U)\}
 \quad (U\cap J=\varnothing,\quad |U|\le v-|J|).
\end{equation}
These are nonempty cosets forming a projective family. Indeed,
each is a fiber of a projection, and an extension can be chosen
before forgetting the coordinates in $J$. For convenience we may
keep the coordinates in $J$ as constants. Whenever the remaining radius is positive we can take the ambient alphabet of coordinate $i$ to be the singleton
\emph{table} $\C(\{i\})$, which can contain many values.
For a left coset $cH$, call $H$ its direction subgroup.
The direction subgroup of $\C(U)$ embeds in the product
of the singleton direction subgroups. Conditioning only shrinks
these subgroups. Consequently all table and nonempty fiber sizes
are invertible in any field whose characteristic avoids the
singleton table sizes. We call such a field \emph{admissible}
for the family, including every field of characteristic zero.

\subsection{Local functions and synchronized width}

For this subsection use the full domain product $X_E$. If $U\subseteq E$
and $a\in X_U$, let $e_{U,a}$ be the indicator of $x|_U=a$.
A function is \emph{local on $U$} if it depends only on these
coordinates. Over a field $K$ let $R_d(K)$ be the span of functions
local on sets of size at most $d$. A member of the span can depend
on every coordinate. Choosing a reference value in each alphabet
gives a basis of the constant $1$ and the nonreference indicators
in that coordinate. Tensor products of these functions with at
most $d$ nonconstant factors form a basis of $R_d(K)$.

For $d\ge r$ take the least family of subspaces
$L_{K,d}\subseteq R_d(K)$, one for each $K\in\Sset$, satisfying
the following rules~\cite{LiW}.
\begin{enumerate}
\item Each forbidden tuple indicator lies in every space.
\item If $f\in L_{K,d}$ and $z$ is a single value indicator, include
$zf$ whenever the product as a function belongs to $R_d(K)$.
\item If $e_{U,a}\in L_{K,d}$ with $|U|\le d$, include the same
tuple indicator in every other field's space.
\end{enumerate}
The least family exists by intersection.
The least $d$ at which a space contains $1$ is $\lambda_{\Sset}$.
In the second rule cancellation takes place before the support test.
In the third rule only Boolean exclusions are transferred.
For example, on bits, $x_1x_2+x_1$ and $x_1x_2$ both acquire
a cubic term when multiplied by $x_3$. Their difference can be
multiplied at level two. Testing just the products of a chosen
basis would miss such combinations.

\subsection{Direct clauses and individual proofs}\label{sec:rules}

For every $i\in E$ and $a\in G_i$ introduce a Boolean bit $x_{i,a}$. Use the
clause $\bigvee_{a\in G_i} x_{i,a}$ and all pairwise exclusions
$\neg x_{i,a}\vee\neg x_{i,b}$ for $a\ne b$. Each forbidden tuple
$u$ on $U$ contributes $\bigvee_{i\in U}\neg x_{i,u_i}$.
An empty forbidden tuple gives the empty clause. A clause is a set
of literals, with tautologies omitted.

A bit $x$ has two formal symbols $x,\bar x$. For a literal $\ell$
let $z_\ell$ denote its opposite symbol. Thus $z_x=\bar x$ and
$z_{\neg x}=x$. For a clause $A$ put
\begin{equation}\label{eq:clause}
 P_A=\prod_{\ell\in A}z_\ell,\qquad
 I_A=\sum_{\ell\in A}(1-z_\ell)-1 .
\end{equation}
On a Boolean assignment with complementary symbols, $P_A$ indicates
falsity, and $I_A\ge0$ is equivalent to satisfaction.
In particular $P_\varnothing=1$.

\paragraph{PCR.}
Over $K$ the available equations are $P_A=0$ for premise clauses,
$u^2-u=0$ for each symbol, and $x+\bar x-1=0$ for each bit.
A line is a formal polynomial asserted to vanish. From lines one
can take a linear combination of two lines or multiply one line
by a single symbol. The last line is $1$. Degree is the maximum
total degree of a written line, with no free Boolean reduction.
Size counts one per line plus all monomial occurrences in its
expanded form, including used premises. Lines may be reused.

\paragraph{Resolution.}
Use weakening (addition of literals) and the inference from $A\vee x$ and $B'\vee\neg x$
to $A\vee B'$, ending with the empty clause. Width counts literals
in the widest written clause and size counts clauses plus literal
occurrences, including used premises. Lines may again be reused.

\paragraph{Real sums of squares.}
An SOS refutation is a polynomial identity over the reals
\begin{equation}\label{eq:identity}
 -1=\sum_j q_j^2+\sum_H h_H H+\sum_{A,j}q_{A,j}^2 I_A .
\end{equation}
The $H$ are the axiom polynomials of PCR, and $A$ ranges over
available clauses. The degree is the maximum formal total degree
of any nonzero summand, including its axiom or inequality factor.
Sizes count summands, axiom references and monomials of the
expanded $h_H,q_j,q_{A,j}$. A square need not be expanded, and
coefficients have unit cost throughout. We permit no products of inequality
premises. The inequalities are optional in constructing upper bounds.

\subsection{Exchange and branching}\label{sec:exchange}

To certify a clause $A$, one method refutes the available premises
together with the units making every literal of $A$ false. A
publication costs the entire certificate plus $1+|A|$. Only its
clause is transmitted. At a node of a binary tree, a list of
publications uses the input, path units, ancestor publications and
earlier publications at that node. An internal node then queries
an unassigned input bit. Its two children receive opposite units.
Each leaf must give a refutation with its available premises.
A branch may neither name new bits nor use a sibling's clauses.

Charge each node, all publications and all leaf refutations.
A one-node tree describes sequential exchange, with the leaf
refutation serving as the final certificate. A tree with no
publications gives the pure case model.
We allow two conventions. One can keep path units explicitly, or
simplify premises by the path assignment, discarding satisfied
clauses and removing false literals. No new variables are introduced
in either convention. In particular SOS uses only \eqref{eq:identity}. No unused input is charged,
and index lengths are excluded. All logarithms are natural.

\section{Conditional averages on local cosets}\label{sec:maps}

Fix a projective coset family through radius $v$ and an admissible
field $K$. The ambient product may use the original alphabets or
their surviving subsets. We write $R_d$ for the corresponding
function space. Each $\C(U)$ is still viewed as a coset in the
original groups.

\subsection{A calculation on three scopes}

Put $V_U=K^{\C(U)}$. For $U\subseteq W$ let $j_U:V_U\to V_W$
be pullback and let $j_U^*$ average over a projection fiber.
The common space $W$ will be specified by the calculation.
Every fiber has the same cardinality. Thus $j_U^*j_U=1$ and
the star is the adjoint for the nondegenerate bilinear forms
\[
    \langle f,g\rangle_U=|\C(U)|^{-1}
          \sum_{a\in\C(U)} f(a)g(a).
\]
We use positivity only when $K=\R$. For $|U\cup V|\le v$ define
\[
       T_{UV}=j_U^*j_V:V_V\longrightarrow V_U,\qquad
       P_{UV}=T_{UV}T_{VU}:V_U\longrightarrow V_U .
\]
One can compute $T_{UV}$ in $W=U\cup V$ or any larger available
scope. Every row of the pair table has the same number of extensions
to $W$, so the conditional averages agree.

\begin{lemma}[Three-scope identities]\label{lem:three}
On a common table the projections $E_U=j_Uj_U^*$ commute. Each
$P_{UV}$ is a self-adjoint idempotent and $P_{UV}T_{UV}=T_{UV}$.
If $|U\cup V\cup Z|\le v$, then on $V_U$ the operators $P_{UV}$
and $P_{UZ}$ commute and
\begin{equation}\label{eq:three}
          P_{UV}T_{UZ}=T_{UV}T_{VZ}=T_{UZ}P_{ZV}.
\end{equation}
\end{lemma}
\begin{proof}
Write $\C(W)=cH$. The fibers over $U$ are the right orbits of
$N_U=\ker(\pi_U|_H)$ in $cH$. Both $N_U$ and $N_V$ are normal in
$H$. Therefore $N_UN_V=N_VN_U$, and every element of the product
has $|N_U\cap N_V|$ representations in either order. Averaging
over one kernel and then the other is simply averaging over their
product. This proves commutation even when $H$ is nonabelian.

Now $P_{UV}=j_U^* E_V j_U$. Inside a product of two such
expressions the intervening $E_U$ can be commuted past the other
projections and absorbed by $j_U^*$ or $j_U$. This gives the
idempotence and commutation claims. Each member of
\eqref{eq:three} reduces to $j_U^*E_Vj_Z$ in the triple table.
Taking $Z=V$ gives $P_{UV}T_{UV}=T_{UV}$.
\end{proof}

For example, on the subgroup of $S_3\times S_3$ consisting of
pairs of equal sign, averaging a function of the second coordinate
given the first retains its two parity-class means. The corresponding
projection has rank two even though the two coordinate sets are
disjoint. Using only functions on the literal intersection of the
scopes would lose this information.

\subsection{A kernel that survives cancellation}

If $f$ is local on $U$, write $f_U$ for its restriction to
$\C(U)$. Define $A_W f=T_{WU}f_U$ whenever the union is available.
For sums of local functions we extend this rule linearly, using
only summands with $|W\cup U|\le v$. This is well defined. Indeed,
expand each function in the tensor basis of Section~\ref{sec:model}.
A basis term on a subtuple has the same conditional average whether
computed there or on its larger scope. The tensor coefficients for
the sum are unique on the ambient product. In particular the scalar
functional $\av f=A_\varnothing f$ is defined on $R_v$.

For $2d\le v$ put
\begin{equation}\label{eq:kernel}
       \N_d(K)=\{f\in R_d:A_U f=0\text{ for every }|U|\le d\}.
\end{equation}
If $f$ is local on a single $U$ of size at most $d$, then
\begin{equation}\label{eq:local}
        f\in\N_d(K)\quad\Longleftrightarrow\quad
        f|_{\C(U)}=0 .
\end{equation}
The forward implication tests on $U$ itself. The reverse follows
by projecting the pair tables. Thus $1\notin\N_d(K)$, and a local
Boolean function passes the same zero test in every admissible field.

\begin{lemma}[Extending a zero test]\label{lem:extend}
Suppose $f$ is a sum of functions on scopes in a finite family
$\I$, and $A_U f=0$ for all $U\in\I$. If
$|W\cup U\cup V|\le v$ for every $U,V\in\I$, then $A_W f=0$.
\end{lemma}
\begin{proof}
Write $h=A_W f=\sum_{V\in\I}T_{WV}f_V$, where the $f_V$ are
the restrictions of the individual summands. By
Lemma~\ref{lem:three}, $h$ lies in $\sum_{V\in\I}\im P_{WV}$.
For each $U\in\I$,
\[
 P_{WU}h=\sum_{V\in\I}T_{WU}T_{UV}f_V=T_{WU}A_U f=0 .
\]
The commuting product $\prod_{U\in\I}(1-P_{WU})$ fixes $h$,
yet annihilates every one of the images in their sum. Hence $h=0$.
No table on the union of all the scopes in $\I$ is required.
\end{proof}

\begin{theorem}[Multiplication at fixed support]\label{thm:mult}
Let $d\ge1$ and $v\ge3d-1$. If $f\in\N_d(K)$ and $b$ is a
function of coordinate $i$ with $bf\in R_d$, then $bf\in\N_d(K)$.
\end{theorem}
\begin{proof}
The claim for constant $b$ is immediate. For nonconstant $b$ use
the tensor expansion of $f$. No nonzero component of exact support
$U$ with $|U|=d$ can omit $i$. Otherwise its product with the
nonconstant part of $b$ gives a nonzero tensor component on
$U\cup\{i\}$. Tensoring with a fixed nonzero vector is injective
over a field. No other support of size at most $d$ can contribute
to that same component of size $d+1$. This would contradict
$bf\in R_d$.

Thus every support $U$ in the expansion satisfies
$|U\setminus\{i\}|\le d-1$. For any $|W|\le d$, set
$Z=W\cup\{i\}$. For two supports $U,V$ in the expansion,
\[
     |Z\cup U\cup V|\le d+1+2(d-1)=3d-1 .
\]
Lemma~\ref{lem:extend} gives $A_Z f=0$. Each product summand
is local on $U\cup\{i\}$ of size at most $d$. Averaging first
over $Z$ and then over $W$ gives, term by term,
\[
                  A_W(bf)=T_{WZ}\bigl(b A_Z f\bigr)=0.
\]
This proves the claim for the product after all cancellations.
\end{proof}

\subsection{The real moment form}

\begin{lemma}[Positivity]\label{lem:gram}
Over $\R$, if $3d\le v$, then $\av(f^2)\ge0$ for $f\in R_d$,
with equality exactly when $f\in\N_d(\R)$.
If $h$ is local on $J$, nonnegative on $\C(J)$, and
$|J|+3d\le v$, then $\av(hf^2)\ge0$.
\end{lemma}
\begin{proof}
Group local summands with the same scope together. For their
restrictions $f_U\in V_U$, the quadratic
form of the sum is
\[
   Q(f)=\sum_{U,V}\langle f_U,T_{UV} f_V\rangle_U .
\]
We prove positivity by eliminating one scope $Z$ at a time.
For every $U$ put $g_U=(1-P_{UZ})f_U$, so $g_Z=0$.
The identities in \eqref{eq:three} give
\[
 (1-P_{UZ})T_{UV}(1-P_{VZ})=T_{UV}-T_{UZ}T_{ZV}.
\]
By adjointness,
\begin{equation}\label{eq:eliminate}
 Q(f)=\left\|\sum_U T_{ZU} f_U\right\|_Z^2+Q(g).
\end{equation}
Induction on the number of summands gives positivity. For any
$|Z|\le d$ we can include it with a zero summand before elimination.
Therefore $Q(f)=0$ forces $A_Z f=0$ for every such $Z$.
Conversely $Q(f)=\sum_U\langle f_U,A_U f\rangle_U$.

For the last assertion, condition on $a\in\C(J)$ and denote the
corresponding functional by $\av^a$. Equal fiber sizes give
\[
  \av(hf^2)=\frac1{|\C(J)|}\sum_{a\in\C(J)}
           h(a)\,\av^a\bigl((f|_{J=a})^2\bigr).
\]
This identity can be verified on each pair of local summands.
The conditioned family has radius at least $3d$, so every
summand is nonnegative.
\end{proof}

\begin{example}[Pairwise agreement alone]\label{ex:triangle}
On three bits let every pair table require its two bits to differ.
The singleton tables are full. This is a projective coset family
through radius two. For signs $s_i=(-1)^{x_i}$,
$\av((s_1+s_2+s_3)^2)=3-6=-3$. In particular the existence of
all the pair averages defining a moment matrix does not guarantee
its positivity. Lemma~\ref{lem:gram} uses triple tables.
\end{example}

\section{Comparing the four widths}\label{sec:degree}

\subsection{Lower bounds from one surviving family}

Suppose $w>r$, and use the terminal family at $v=w-1$.
When $w=r$ all four lower bounds in Theorem~\ref{thm:width}
are immediate from $r\ge1$ and $\lambda_{\Sset}\ge r$.
In this section use the full ambient product. Evaluate a symbol
$x_{i,a}$ as the value indicator of $a$ and $\bar x_{i,a}$ as
its complement. This substitution takes any formal degree-$d$
polynomial into $R_d$.

\paragraph{Synchronized closure.}
If $d\ge r$ and $3d-1\le v$, the spaces $\N_d(K)$ contain all
forbidden indicators by \eqref{eq:local}. They are closed under
the prescribed multiplication by Theorem~\ref{thm:mult}.
They also respect the transfer rule, by the pointwise zero test
on the same table in each field. The least closure lies in
these spaces and consequently cannot contain $1$. At the detecting
level this implies $3\lambda_{\Sset}-1>v$.

\paragraph{PCR.}
We can save one coordinate here because PCR charges the formal
degree of the product. Suppose a refutation has degree $d$ with
$3d-2\le v$. We have $d\ge1$, since $w>r$ rules out the empty
input clause. For each evaluated line $f\in R_d$ we prove only
\begin{equation}\label{eq:test}
             A_W f=0\qquad (|W|\le d-1).
\end{equation}
These tests are defined since $2d-1\le3d-2$. A used forbidden
monomial has scope at most $d$, even when $d<r$, and vanishes
on its table. The one-hot and Boolean axioms vanish identically
on the ambient product. Linear combinations preserve \eqref{eq:test}.

Suppose a nonzero formal line is multiplied by a symbol at $i$.
Before multiplication its degree is at most $d-1$. Thus its
evaluation $f$ has a decomposition on scopes of size at most
$d-1$, all covered by the induction hypothesis. Put
$Z=W\cup\{i\}$. For any two such scopes $U,V$,
\[
       |Z\cup U\cup V|\le d+2(d-1)=3d-2 .
\]
Lemma~\ref{lem:extend} gives $A_Z f=0$. For the evaluated symbol
$b$ this implies $A_W(bf)=T_{WZ}(b A_Z f)=0$. A zero formal
line causes no difficulty. The last line fails even the test
$W=\varnothing$. This proves \eqref{eq:pc}. The same reasoning
cannot be used for functional multiplication, where the input to
the multiplication may already have support degree $d$.

\paragraph{Resolution.}
Suppose the width is $a$ and $a+1\le v$. Each derived clause is
valid on its coordinate table. Indeed a falsifying tuple for a
resolvent extends to include the pivot coordinate, adding at most
one coordinate. This extension falsifies a premise. Weakening is
handled by projection. This contradicts derivation of the empty
clause.

\paragraph{SOS.}
Let $\Delta$ be the degree of an identity \eqref{eq:identity}.
Suppose $v\ge r+3\lfloor\Delta/2\rfloor$. This implies $v\ge\Delta$.
Each summand $h_H H$ has zero average. For the only nontrivial
case, a forbidden monomial, pair it with each monomial of $h_H$.
The union of their coordinates has size at most $\Delta$, since
formal degrees add for a nonzero polynomial product. The equation
vanishes on that union. Each polynomial being squared evaluates
into $R_{\lfloor\Delta/2\rfloor}$. Each $I_A$ is nonnegative on
its local table of at most $r$ coordinates, including the one-hot
clauses, which use a single coordinate. Lemma~\ref{lem:gram}
therefore makes the average of the right side nonnegative,
whereas $\av(-1)=-1$. In fact for $\Delta=2d\ge2$ every
$I_A$ here has formal degree one, so $\deg q_{A,j}\le d-1$.
In this case the same proof gives $w\le\max\{3d,r+3(d-1)\}$.

\subsection{Compiling table deletions}\label{sec:compile}

The upper bounds here apply to arbitrary finite-domain relations.
Write
\[
       M_{U,a}=\prod_{i\in U}x_{i,a_i}
       \quad\text{and}\quad
       T_w=\sum_{j=0}^w\binom nj B^j .
\]
The monomial $M_{U,a}$ evaluates to $e_{U,a}$. For every tuple
deleted at width $w$, record a reason. An initial deletion has a
violated constraint. A later deletion either has a previously
deleted restriction, or has all its extensions to some one larger
scope already deleted. Record a deletion only after all its reasons are available.
An empty table gives a deletion of the empty tuple by the same
rules. There are at most $T_w$ records.

\paragraph{In the synchronized spaces.}
A deleted restriction excludes every extension by multiplication.
In the reverse direction the indicator of a tuple is the sum of
the indicators of its extensions to the chosen scope. All these
operations stay within level $w$, proving $\lambda_{\Sset}\le w$.

\paragraph{PCR and resolution.}
In PCR derive $M_{U,a}=0$ for each deletion. Initialization and
exclusion by a restriction use simple multiplication. For reverse
projection eliminate one extra coordinate at a time with
\begin{equation}\label{eq:one}
                         \sum_{a\in G_i} x_{i,a}-1=0 .
\end{equation}
To derive \eqref{eq:one}, start with $\prod_a\bar x_{i,a}=0$.
Replace one factor at a time using the twin equation with the other
factors as multiplier. In $\prod_a(1-x_{i,a})$ all terms with at
least two distinct variables vanish by the pairwise exclusions.
This calculation uses degree at most $B$ and no division. Multiply
the resulting linear equation by the retained tuple monomial and
subtract the sum of the extension equations. This step has degree
at most $w$. Thus $D_K\le\max\{B,w\}$.

In resolution record the clause forbidding the deleted tuple.
Use weakening for a restriction and, for the reverse step, resolve
the extension clauses successively against the at-least-one clause
of the extra coordinate. The retained negative
clause has at most $w-1$ literals. There are at most
$B$ positive literals initially and at most $B-1$ after the
first resolution. Counting the original tuple clauses as well, the width is at most $\max\{B,w,w+B-2\}$.
Both procedures
end at the empty tuple.

\paragraph{A static real certificate.}
For each deletion we seek a representation of $-M_{U,a}$ as a sum
of squares plus a polynomial combination of the original equations.
For an initial deletion, multiply the violated forbidden monomial
by the remaining factors with a minus sign. For a deletion by a
restriction let $M$ be the shorter monomial and $M'$ the longer.
Use
\begin{equation}\label{eq:neg}
       -M'=-M+(M-M')^2+\bigl((M-M')-(M-M')^2\bigr).
\end{equation}
The parenthesized correction is a combination of the idempotence
equations of degree at most $2w$. Indeed reduce the products
$M^2,MM',(M')^2$ by replacing $u^2$ with $u$ one factor at a
time. They reduce respectively to $M,M',M'$.
For a reverse projection, add the negative extension monomials
and the retained monomial times \eqref{eq:one}. The derivation
of \eqref{eq:one} above gives an equation combination of degree
at most $B$ before multiplication, hence at most $w+B-1$
afterwards. Repeating this eliminates all extra coordinates.
The resulting representation of $-1$ has the claimed degree.

\begin{lemma}[Cost of compilation]\label{lem:cost}
For fixed $B$, all three individual refutations above have size
$T_w^{O_B(1)}$, counting only used inputs.
\end{lemma}
\begin{proof}
For each deletion the auxiliary tree for eliminating extra
coordinates has at most $(w+1)B^w$ nodes. In PCR and resolution
use previously recorded lines as premises. Each local step uses
polynomially many symbols and terms in $w$ for fixed $B$.
For SOS we must produce one identity, so line reuse needs a
separate argument. In \eqref{eq:neg} and the projection steps
each earlier negative monomial is used only by addition, with a
nonnegative coefficient. Starting from the last record, propagate
multiplicities backwards along all uses. Include each local
equation correction with its total multiplicity and scale the
corresponding square root polynomial by the square root of that
multiplicity. The intermediate negative monomials cancel.
This yields an identity with one copy of each local contribution.
The local idempotence corrections have $O(w)$ terms before collecting,
and \eqref{eq:one} costs a constant for fixed $B$. Since
$T_w\ge\max\{n,B^w\}$, the claimed bound follows.
\end{proof}

These proofs give Theorem~\ref{thm:width}. By the binomial bound
$\log T_w=O_B(w\log(en/w))$, Lemma~\ref{lem:cost} proves all the
upper bounds in Theorem~\ref{thm:size}. Locating the violated
constraints may require reading the entire input. The bound counts
proof size, not that search time.

\section{A size lower bound for mixed proofs}\label{sec:lower}

In a proof of small size there are few written products. By fixing
some coordinates in a surviving table, we can make all these
products simultaneously simple. We then test a proposed clause
by fixing a tuple that falsifies it. These two restrictions cost
separate portions of the available radius.

\subsection{Reducing the supports}

Use the terminal family through $v=w-1$. Assume $v\ge12r$ and set
\[
             t=\lfloor v/2\rfloor,\qquad b=\lfloor v/12\rfloor .
\]
In particular $b\ge r$. Make the following list of products, each
of whose factors is a symbol of a bit.
\begin{enumerate}
\item For each node $\rho$ include the product $p_\rho$ of the
symbols asserting the truth of its path units, with $p_{\rm root}=1$.
For every published clause $A$ include $P_A$.
\item Include each monomial of every PCR line, and $P_A$ for
each resolution line $A$ in every certificate.
\item For each SOS certificate include every monomial of the
polynomials $q_j,h_H,q_{A,j}$ in \eqref{eq:identity}.
\end{enumerate}
Ignore coefficients. The length $M$ is at most a constant times
the written size $s$. Even a long path contributes just one product
at its node. Input clauses need no additional entries since they
each use at most $r$ coordinates.

At any stage of conditioning as in \eqref{eq:cond}, evaluate the
bits on the product of the current singleton tables, with fixed
coordinates retained as constants. Call a product \emph{dead} if
a factor is identically zero there, and \emph{live} otherwise.
Its active set consists of the coordinates with at least one
nonconstant factor. A live product may still vanish on all local
tuples. This definition of death identifies a specific factor,
which will matter for inequalities.

The next lemma is the single-coordinate case of the simultaneous
restriction argument of~\cite[Lemma~5.1]{LiW}. We
include the proof to keep track of forced literals.

\begin{lemma}[Simultaneous restriction]\label{lem:prune}
If $M\exp(-t(b+1)/(Bn))<1$, one can fix at most $t$ coordinates
to a tuple of the family so that each listed product is dead
or has at most $b$ active coordinates.
\end{lemma}
\begin{proof}
Start with no pins. At each of $t$ steps choose a uniformly random
coordinate from all $n$ coordinates, allowing repetitions. For a
new coordinate choose its value uniformly from its current
singleton table and condition on that value. These choices extend
the previously fixed tuple in the original family. Every remaining
singleton table can only shrink.

For a fixed product the event of being live with more than $b$
active coordinates cannot become true once false. While true, with
probability at least $(b+1)/n$ the next choice is active. A
nonconstant factor there can be made zero by at least one of at
most $B$ values. Thus the conditional chance of leaving this event
is at least $(b+1)/(Bn)$. Multiplying the conditional bounds and
summing over the list proves the lemma.
\end{proof}

\subsection{Testing a publication}

Suppose the restriction in Lemma~\ref{lem:prune} has been made.
Denote the remaining family by $\mathcal D$. Its radius is at
least $v-t\ge6b$. All references to active sets in the next
definition are evaluated at this stage. Write $S_\rho$ for the
active set of $p_\rho$ and $S_A$ for that of $P_A$.

\begin{definition}
A node is \emph{viable} if $p_\rho$ is live and equals one on
some tuple of $\mathcal D(S_\rho)$. A publication of $A$ at $\rho$
is \emph{valid} if either product is dead, or if
\begin{equation}\label{eq:message}
          p_\rho P_A=0\quad\text{on }\mathcal D(S_\rho\cup S_A).
\end{equation}
\end{definition}

When both products are live, the table in \eqref{eq:message} uses at most $2b$ coordinates.
This test retains the path hypothesis. A message need hold only
on paths that can use it.

\begin{lemma}\label{lem:branch}
Every publication is valid, and no leaf is viable.
\end{lemma}
\begin{proof}
Order the publications with ancestors first, preserving the order
at each node. Assume the earlier publications are valid. A failure
of \eqref{eq:message} provides a tuple on $J=S_\rho\cup S_A$
where both products are one. For a viable leaf with all its
publications valid, take instead $J=S_\rho$ and a witnessing tuple.
In both cases condition $\mathcal D$ on the tuple. The resulting
family has radius at least $4b$, and we again use its singleton
tables as the ambient alphabets.

All path units and, in the publication case, all units falsifying
the proposed clause now hold identically. Every available earlier
message holds on its remaining active scope. To see this, suppose
it was published at $\sigma$ on the current path. Its path product
is a subproduct of $p_\rho$ and is fixed to one. A dead falsity
product stays dead. Otherwise, adjoin the coordinates in $J$ to
the earlier active scopes and project to the table used in
\eqref{eq:message}. This uses at most $4b$ coordinates of
$\mathcal D$. Any tuple on a further reduced scope extends to
this test by projectivity. Hence the message holds there as well.
Input clauses hold by the same extension argument using their
original scopes. After this second conditioning all path bits are fixed.
In a retained clause a literal deleted as false contributes
a factor $1$ to $P_A$ and zero to the truth count in $I_A$.
Thus both expressions are unchanged, and a forced true literal
cannot have been deleted as false.

We show that none of the three methods can supply the required
refutation under this conditioning. Products that were dead stay
dead, and every remaining listed product depends on at most $b$
coordinates.

\paragraph{PCR.}
Every evaluated line belongs to $R_b$, although its formal
degree can be arbitrarily large. Premise equations are either
identically zero or local zeros on at most $b$ coordinates.
By \eqref{eq:local} and Theorem~\ref{thm:mult}, their whole
derivation lies in $\N_b(K)$. Admissibility persists under both
conditionings. This rules out the last line $1$.

\paragraph{Resolution.}
Every written clause either has an identically true literal or
uses at most $b$ active coordinates. A local falsification of a
resolvent extends by the pivot coordinate if needed. Every other
premise literal occurs in the resolvent, so one premise is then
false on a local tuple. This proves validity of all lines by
induction, using projection for weakening. The empty clause fails
the test.

\paragraph{Real sums of squares.}
Each $q_j,h_H,q_{A,j}$ evaluates into $R_b$. Every $H$ vanishes
identically or is a local zero on a scope of size at most $b$.
Thus $\av(h_H H)=0$, by evaluating each product on at most $2b$
coordinates. Lemma~\ref{lem:gram} gives $\av(q_j^2)\ge0$.
If $P_A$ has no zero factor, $I_A$ is nonnegative on a scope of
size at most $b$, so $\av(q_{A,j}^2 I_A)\ge0$ by the same lemma.

There is one more case. A forced true literal $\ell_0$ makes
$P_A=0$, but $I_A$ can still involve many coordinates. Here
\[
                 I_A=\sum_{\ell\in A\setminus\{\ell_0\}}(1-z_\ell).
\]
Each summand is nonnegative on one coordinate. Apply
Lemma~\ref{lem:gram} separately to each, using $3b+1\le4b$.
After evaluation, each product just averaged belongs
to $R_{3b}$, including the sum over a long clause. The formal
identity remains an equality of functions, so a single linear
functional applies to both sides. The average of the right side is nonnegative,
contradicting the left side $-1$.

Thus no first invalid publication can occur, and the same argument
excludes a viable leaf.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:size}]
The root is viable. At a viable internal node extend a witnessing
tuple to the queried coordinate, if necessary, and take the child
selected by its bit. Its path product equals one there, so is live.
Its active set is contained in the enlarged scope. Projection gives
a witness for the child. Iterating gives a viable leaf, contrary
to Lemma~\ref{lem:branch}. Accordingly the hypothesis of
Lemma~\ref{lem:prune} must fail. For $v\ge12r$ this gives
\[
         \log M\ge\frac{t(b+1)}{Bn}\ge\frac{v^2}{36Bn}.
\]
Since $M=O(s)$ and $v=w-1$, this proves the lower bound after
adjusting the constant. For $w\le12r$ the lower bound follows
from $\log(2+s)\ge\log 2$ and $w^2/n\le w$. A single certificate
is a one-node tree, so the argument includes all the stated
models. Section~\ref{sec:compile} supplies their upper bounds.
\end{proof}

\section{Sharpness and the role of the characteristic}\label{sec:example}

Let the edges of a connected graph carry bits. Each vertex $u$
requires the sum on its star to equal $c_u$ modulo two. We take
$\sum_u c_u=1$ in $\F_2$. These Tseitin constraints are cosets.
Adding the equations gives a contradiction. Flipping any one
charge makes the system solvable, since we can choose the bits
off a spanning tree and solve from its leaves towards the root.

\subsection{Two ways to propagate parity}

We record the two operations that will separate local tables
from algebraic deductions.

\paragraph{Choosing the location of an exception.}
Suppose that for every set $U$ of at most $v$ deleted edges we
can select a component $L(U)$ of the remaining graph containing
an edge, with $L(V)\subseteq L(U)$ whenever $U\subseteq V$.
Then $w>v$ for $v\ge r$. Use as the table on $U$ the projections
of all solutions after flipping one charge in $L(U)$. Moving
that exception along a path in $L(U)$ toggles bits outside $U$,
so the table is independent of the vertex chosen. For nested
scopes choose a common exception. The projections agree, and
a vertex whose whole star is in $U$ is isolated and cannot carry
the exception.

Parities valid on two scopes can be added in a
projective family whenever their union fits. Extend a tuple on
the symmetric difference to the union, add modulo two, and
project. We use this rule to prove detection.

\paragraph{Moving one sign.}
Work over a field of characteristic different from two. Set
$s_i=1-2x_{i,1}$ and $s_A=\prod_{i\in A}s_i$ with $s_\varnothing=1$.
Write $A\sim_\epsilon B'$ to mean the equation
$s_A-\epsilon s_{B'}=0$, where $\epsilon=\pm1$.
Signs multiply when equations are chained by linear combination.
For a star $D$ of charge $c$ and any $A\subseteq D$ we have
$A\sim_{(-1)^c}D\setminus A$. Its expansion in tuple indicators
uses only forbidden tuples. In formal PCR one obtains this expansion
by replacing $1$ on a missing coordinate by $x_{i,0}+x_{i,1}$,
using \eqref{eq:one}. For a factor $s_i$ use
$s_i=x_{i,0}-x_{i,1}$ by the same equation. The degree is at most $\max\{2,|D|\}$.

Multiplying a relation by $s_i$ toggles membership of $i$ on
both sides. At functional level $d$, the move is legal whenever
the two resulting sets have sizes at most $d$. Indeed for the
difference $f$, $x_{i,1}f=(f-s_i f)/2$ then belongs to $R_d$.
In PCR a move from terms of degree at most $d$ costs at most
$d+1$ in degree, since
\[
                 s_i^2-1=4(x_{i,1}^2-x_{i,1})
\]
can be subtracted with the remaining factors as multiplier,
expanded term by term. For clarity, the multiplication of the relation by $s_i$ is
implemented as one symbol multiplication followed by a linear
combination. A relation $A\sim_{-1}A$ gives $s_A=0$
by division by two. Toggling away its factors gives $1=0$.

\paragraph{A nine-edge example.}
On $K_{3,3}$ number the edges $1,\ldots,9$ in row order in a
$3\times3$ array with stars $R_i$ and $C_i$.
After deleting at most five edges choose the component on more
than three vertices if it exists. Otherwise at least four edges
remain and each component is a tree on at most three vertices.
There must be two induced three-vertex paths. Choose either by
a fixed rule. Restoring any edge joins the two paths, so the
choices are nested. This gives $w\ge6$. Starting at the empty
set and toggling $R_1,C_1,R_2,C_2,R_3,C_3$ in order gives
successive unions of sizes $3,5,6,6,5,3$ and ends at the empty
set with odd parity. Hence $w=6$.

For the algebraic calculation, digits denote sets of edge numbers.
\[
  16\xrightarrow{R_2}145\xrightarrow{C_1}57
  \xrightarrow{R_3}589\xrightarrow{C_2}29
  \xrightarrow{C_3}236\xrightarrow{R_1}16 .
\]
Each arrow uses a star relation multiplied by signs common
to the endpoints. These products introduce no repeated factor,
so both functional and formal degrees stay at most three.
The walk gives $2s_{\{1,6\}}=0$. Stripping two signs takes formal
degree at most three. Thus $\lambda_{\Sset}=D_K=3$ for the fields
of Theorem~\ref{thm:sharp}. The baseline is three, and every PCR
refutation needs a forbidden triple since the one-hot axioms
alone are consistent.

\subsection{Equality in the upper bound on \texorpdfstring{$w$}{w}}\label{sec:gp}

\begin{proposition}\label{prop:gp}
On the generalized Petersen graph $G(7,2)$ with odd total charge,
$w=8$, $\lambda_{\Sset}=3$ and $D_K=4$ for the fields of
Theorem~\ref{thm:sharp}.
\end{proposition}
\begin{proof}
Use vertices $a_i,b_i$, with indices modulo seven. The edges are
\[
 B_i=a_{i-1}a_i,\qquad e_i=b_{i-1}b_{i+1},\qquad y_i=a_i b_i .
\]
\begin{figure}[H]
\centering
\begin{tikzpicture}[scale=.98,every node/.style={font=\small}]
\foreach \i in {0,...,6} {
  \coordinate (a\i) at ({90-360*\i/7}:1.85);
  \coordinate (b\i) at ({90-360*\i/7}:1.1);
}
\foreach \i [evaluate=\i as \j using {int(mod(\i+1,7))},
             evaluate=\i as \k using {int(mod(\i+2,7))}] in {0,...,6} {
  \draw (a\i)--(a\j) (b\i)--(b\k) (a\i)--(b\i);
}
\draw[highlight,line width=1.8pt] (a6)--(a0)--(a1)--(b1)--(b6)--cycle;
\foreach \i in {0,...,6} {
 \fill (a\i) circle(1.65pt) (b\i) circle(1.65pt);
 \node at ({90-360*\i/7}:2.18) {$a_{\i}$};
 \node[inner sep=0pt] at ({102-360*\i/7}:1.29) {$b_{\i}$};
}
\node[anchor=west,align=left,text width=7.9cm] at (3,0) {
  \textbf{One of the seven pentagons}\\[4pt]
  From $a_6$ follow $B_0$ and $B_1$ to $a_1$.
  The spoke $y_1$ leads to $b_1$, where the inner edge
  $e_0$ returns to $b_6$. The spoke $y_6$ closes the cycle.
  The other six pentagons are its rotations.};
\end{tikzpicture}
\caption{The two layers of $G(7,2)$. Only marked points are vertices.}
\label{fig:gp}
\end{figure}
\paragraph{Why seven coordinates do not suffice.}
Every set of at most seven vertices induces at most as many
edges as vertices. To see this, first note that the two layers
are seven-cycles. A cycle using spokes uses an even number,
and four spokes require at least eight edges. With two spokes,
the shortest possibility has two outer edges and one inner edge
besides the spokes. In particular there are no shorter cycles.
One outer edge and two inner edges cannot give a pentagon,
since $\pm4\not\equiv\pm1\pmod 7$. Thus every pentagon uses
$B_i,B_{i+1},e_i,y_{i-1},y_{i+1}$ for some $i$.
Two distinct pentagons share at most one edge.

If the induced edge bound fails, some connected component has
at least two distinct cycles. Two cycles sharing at most one
vertex need at least nine vertices. Otherwise a path of one
cycle off the other, together with the two arcs between its
endpoints, gives three internally disjoint paths. Their lengths
$p\le q\le r'$ satisfy $p+q\ge5$ and $p+q+r'\le8$.
The only possibility is $(2,3,3)$, giving two pentagons that
share two edges, a contradiction.

After deleting at most seven edges at least fourteen edges
remain. Select a component on more than seven vertices if one
exists. Otherwise the induced edge bound is tight in every
component, each contains a cycle, and every deleted edge goes
between components. Each component has at least five vertices,
so there are exactly two, both of size seven. Fix the one
containing $a_0$ in this case. Restoring any deleted edge joins
the components. These choices are nested, proving $w\ge8$.

\paragraph{A closed chain of seven relations.}
Write $\epsilon_i=(-1)^{c_{a_i}+c_{b_i}}$. The stars at $a_i$
and $b_i$ give the successive sets
\[
 \underbrace{\{B_i,e_{i-1}\}}_{U_i}
 \ \xrightarrow{a_i}\ \{B_{i+1},y_i,e_{i-1}\}\
 \xrightarrow{b_i}\ \underbrace{\{B_{i+1},e_{i+1}\}}_{V_i}.
\]
Eliminate the middle term to get $U_i\sim_{\epsilon_i}V_i$.
Only now multiply by $s_{e_i}$. For $T_i=\{B_i,e_{i-1},e_i\}$
this gives $T_i\sim_{\epsilon_i}T_{i+1}$. The product of the
seven signs is $-1$, so we get $2s_{T_0}=0$ and hence a refutation.
The computation uses functional level three and formal degree
at most four, including the stripping step. The baseline forces
$\lambda_{\Sset}=3$. By \eqref{eq:sync}, $w\le8$.
Since $3\cdot3-2=7$, \eqref{eq:pc} rules out formal degree three.
\end{proof}

\subsection{Why the coefficient three is necessary}\label{sec:triangle}

\begin{proposition}\label{prop:triangle}
For every $m\ge2$ there is a connected graph of maximum degree
three whose odd-charge system satisfies
\[
          w=3m,\qquad \lambda_{\Sset}=m+1,\qquad
          m+1\le D_K\le m+2
\]
for the fields of Theorem~\ref{thm:sharp}.
\end{proposition}

\Needspace{11\baselineskip}
\paragraph{Construction.}
Start with a triangle and put $m$ distinct external edges on
each side. Replace each corner by the following graph, with
one path for each of the $2m$ incident external edges. Call the
paths wires. The top vertex of each wire is the endpoint of
its external edge. Its bottom vertex is a leaf. Order the
$\binom{2m}{2}$ unordered pairs of wires. For each pair add a
single edge, called a rung, between fresh vertices on the two
wires. Each wire encounters its $2m-1$ rung endpoints in the
chosen order from top to bottom. The first endpoint is its
top vertex. Consecutive endpoints are joined by wire edges, and the
last is joined to the leaf. All nonleaf vertices have degree
three. There are $3m$ external edges, $6m(2m-1)$ wire edges and
$3m(2m-1)$ rungs. Give the graph any charges of odd total parity.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1cm,y=1cm, every node/.style={font=\small}]
\coordinate (A) at (0,1.3);
\coordinate (B) at (-1.55,-1.25);
\coordinate (C) at (1.55,-1.25);
\foreach \u/\v in {A/B,B/C,C/A}{
  \draw[semithick] (\u) to[bend left=5] (\v);
  \draw[semithick] (\u) to[bend right=5] (\v);
}
\foreach \u in {A,B,C}{\filldraw[fill=white,thick] (\u) circle (0.14);}
\node[above=4pt] at (A) {$A$};
\node[below=4pt] at (B) {$B$};
\node[below=4pt] at (C) {$C$};
\node[fill=white,inner sep=1pt] at (-1.13,.22) {$X$};
\node[fill=white,inner sep=1pt] at (1.13,.22) {$Y$};
\node[below=3pt] at (0,-1.25) {$Z$};
\draw[->,semithick] (1.8,0)--(3.1,0) node[midway,above=1pt] {at $A$};
\begin{scope}[shift={(3.8,0)}]
\foreach \x/\t in {0/X_1,1.5/X_2,3/Y_1,4.5/Y_2}{
  \draw[semithick] (\x,1.45)--(\x,-1.45);
  \node[above] at (\x,1.45) {$\t$};
  \fill (\x,-1.45) circle(1.8pt);
}
\foreach \x/\xx/\y in {0/1.5/1,0/3/.6,0/4.5/.2,1.5/3/-.2,1.5/4.5/-.6,3/4.5/-1}{
  \draw[white,line width=3.8pt] (\x,\y)--(\xx,\y);
  \draw[highlight,line width=1.15pt] (\x,\y)--(\xx,\y);
  \fill[highlight] (\x,\y) circle(2.1pt);
  \fill[highlight] (\xx,\y) circle(2.1pt);
}
\node[below] at (2.25,-1.48) {leaves};
\end{scope}
\end{tikzpicture}
\caption{The construction for $m=2$. Each corner on the left is
replaced as on the right. A rung joins only its two marked
endpoints. A crossing without a dot is not a vertex.}
\label{fig:corner}
\end{figure}

\begin{proof}
\textit{Survival below $3m$.}
Assign each graph edge to one external edge. An external edge
is assigned to itself. A wire edge is assigned to the external
edge at its top. Assign each rung to the external edge of one
of its two wires, choosing once and for all. When a graph edge
is deleted, mark its assigned external edge. Fewer than $3m$
deletions leave an unmarked external edge.

All unmarked external edges lie in the same remaining component.
Indeed any two have a corner in common. Their two wires there
are intact and so is the rung between them, since its deletion
would mark one of the two edges. Select this component. On
restoring edges the set of unmarked edges can only grow, so the
component choices are nested. The exception argument gives
$w\ge3m$.

\medskip
\noindent\textit{Detection at $3m$.}
At a corner, start with the $2m$ edges incident to its leaves
and move upwards through the rungs in reverse order. Keep one
current edge on each wire. Initially their total parity is the
sum of the leaf charges. At each step the two lower edges of
the rung endpoints are current, by the common ordering. On the
five edges of the two stars, add their equations and project
away the rung. This gives an equation on the four wire edges.
Combine it with the current parity equation to replace the two
lower edges by the two upper ones and add the two vertex charges.
Only $2m+2$ edges are needed in this second step. In particular,
for $m=2$, eliminating the rung first keeps the union size at six.

Since $\max\{5,2m+2\}\le3m$, the parity on all external edges
at each corner equals the total charge of that corner in any
projective family through $3m$. On the $3m$ external edges
these three equations contradict one another. This proves $w=3m$.

\medskip
\noindent\textit{Algebra at level $m+1$.}
Instead of a single parity on $2m$ current edges, keep a relation
$L\sim_\epsilon R$ for a partition into two sets of size $m$.
At the leaves every sign has a prescribed value. Each side's
product can therefore be equated to its prescribed value by
successively multiplying the individual equations by at most
$m-1$ other signs and adding. The initial $\epsilon$ is the
product of the leaf signs.

At any step we may exchange one edge of $L$ with one of $R$.
Toggle first the edge in $L$ on both sides, then the edge in $R$.
The intermediate sizes are $m-1,m+1$. Such exchanges realize
any balanced partition. Put the two current edges at the next
rung on the same side. If they are $a,b$, the upper edges are
$a',b'$ and the rung is $z$, the two star equations give
\[
            \{a,b\}\ \longrightarrow\ \{a',z,b\}\
                        \longrightarrow\ \{a',b'\}.
\]
Chain these relations before multiplying by the other $m-2$
signs on that side. This replaces the two edges and updates
$\epsilon$ by the product of the two vertex signs. The largest
support of a term is at most $\max\{3,m+1\}=m+1$.

For example, when $m=2$, a step can begin with a relation
between $\{a,c\}$ and $\{b,d\}$ while the next rung needs $a,b$.
Toggling $c$ and then $b$ changes the two sets first to
$\{a\},\{b,c,d\}$ and then to $\{a,b\},\{c,d\}$.
The rung can now replace $a,b$ by $a',b'$.

Finally partition by the two incident bundles at each corner.
The three relations between the three bundle products form a
closed chain with sign $-1$. The product of signs on one bundle is therefore
equated to its negative. Divide by two and strip its $m$ factors. This proves $\lambda_{\Sset}\le m+1$ and gives
formal degree at most $m+2$ with the Boolean corrections above.
The lower bounds follow from $w=3m$ and
\eqref{eq:sync}--\eqref{eq:pc}.
\end{proof}

Propositions~\ref{prop:gp} and~\ref{prop:triangle} prove
Theorem~\ref{thm:sharp}. In the second family both
$w/\lambda_{\Sset}$ and $w/D_K$ tend to three. The construction
addresses the width and degree constants. It does not assert
that $w$ grows linearly in the number of edges, which is quadratic
in $m$.

\subsection{Fewer excluded primes}
We now lift the same type of parity condition to permutations.
The ambient group order will have a prime divisor that disappears
when we compute the orders relevant to the conditional averages.

\begin{proposition}\label{prop:s4}
There are inconsistent instances of arity three with all groups
equal to $S_4$ and $w=\Omega(n)$. Every model of
Theorem~\ref{thm:size} with PCR fields of characteristic zero
or odd characteristic has cost $\exp(\Theta(n))$, even if the
list includes characteristic three. In characteristic two the
minimum PCR degree is exactly $24$ and a refutation at this
degree has size $O(n\log n)$.
\end{proposition}
\begin{proof}
Take a family of connected cubic expanders on $m$ vertices with
edge expansion at least $h>0$ independent of $m$
(see~\cite{HLW}). Thus at least $h|L|$ edges leave any vertex
set $L$ of size at most $m/2$. The $n=3m/2$ coordinates are the
edges. Restrict each coordinate by a unary constraint to
\[
            H=\langle(1234),(13)\rangle\le S_4.
\]
Conjugation by $(13)$ inverts the four-cycle, so $H$ is dihedral
of order eight. Let $\chi:H\to\F_2$ be the surjective parity
homomorphism, equal to one on odd permutations. Choose charges
$c_u\in\F_2$ of odd total parity. The relation at vertex $u$ is
\begin{equation}\label{eq:tseitin}
       g_e\in H\quad(e\ni u),\qquad
       \sum_{e\ni u}\chi(g_e)=c_u.
\end{equation}
It is a coset of a subgroup of $H^3$ and hence also of $S_4^3$.
Summing the equations counts each edge twice, proving inconsistency.

Delete any set $U$ of fewer than $hm/2$ edges. The remaining
graph has a unique component of more than $m/2$ vertices.
Otherwise applying expansion to all components gives
$hm\le 2|U|$. Choose a vertex $z$ in the large component,
flip its charge and project all solutions of the modified
system onto $U$. This gives a nonempty coset. Indeed the changed
charges have even total, so after setting signs off a spanning
tree one can solve for tree signs from the leaves towards the
root and lift each sign to $H$.

The projection is independent of $z$. To move the exception to
another vertex of the same component, multiply the edge labels
along a connecting path by a fixed odd element of $H$. This changes
the two endpoint parities only, leaving $U$ unchanged. For
$U\subseteq V$ the large component after deleting $V$ lies inside
the one after deleting $U$. Using a common exception shows
projectivity. A vertex with all its incident edges in $U$ is
isolated after deletion and cannot be the exception. Thus the
tables respect the original instance, which proves $w=\Omega(n)$.

At level $w-1$ for sufficiently large $n$, every surviving
singleton table is a coset inside $H$ by the unary constraints.
Its size divides eight, although three divides $|S_4|=24$.
Theorem~\ref{thm:size} with the singleton criterion now gives
the asserted costs.

Finally work in characteristic two. For each vertex derive
\[
            \sum_{e\ni u}\sum_{\substack{a\in H\\\chi(a)=1}}
                    x_{e,a}-c_u=0.
\]
Expand the constant and each single-coordinate indicator over
all triples of incident labels using the already derived linear
equations \eqref{eq:one}. Each expansion step uses degree at most
three. The coefficient on each allowed tuple vanishes, and every
other monomial is a forbidden input. This derives the displayed
line at cost bounded independently of $m$. Add the lines along
a balanced binary tree. At each level the sums involve disjoint
sets of vertices, so their total number of monomials is $O(m)$.
The final line is $1$. The depth is $O(\log m)$, giving the stated
size including intermediate polynomials.

For the reverse degree bound set every $x_{e,a}=0$ and every
$\bar x_{e,a}=1$. This satisfies all equations except the
at-least-one clauses. A refutation must therefore use at least
one such axiom, which in the stipulated encoding has degree $24$.
This last constant depends on the encoding.
\end{proof}

The parity obstruction in this example factors through an
abelian quotient of $H$. The projection argument of Lemma~\ref{lem:three} uses only normality of the
projection kernels, with no reduction to an abelian quotient.

\Needspace{14\baselineskip}
\phantomsection\addcontentsline{toc}{section}{Funding}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\phantomsection\addcontentsline{toc}{section}{AI use declaration}
\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\phantomsection\end{document}